\documentclass[aps,prl,reprint,10pt,amsmath,amssymb,superscriptaddress,floatfix]{revtex4-2}

\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{microtype}
\usepackage{graphicx,booktabs}
\usepackage{xcolor}
\definecolor{sea}{HTML}{095579}
\usepackage{amsthm}
\usepackage[
  hypertexnames=false,colorlinks=true,
  linkcolor=sea,
  citecolor=sea,
  urlcolor=sea,
  pdftitle={Transverse response and monomer attraction on the cubic lattice},
  pdfauthor={Jiaxu Wen}
]{hyperref}

\DeclareMathOperator{\Tr}{Tr}

\DeclareMathOperator{\Cov}{Cov}
\DeclareMathOperator{\Var}{Var}
\DeclareMathOperator{\dist}{dist}
\DeclareMathOperator{\ent}{ent}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}

\theoremstyle{remark}

\begin{document}
\raggedbottom

\title{Transverse response and monomer attraction on the cubic lattice}

\author{Jiaxu Wen}
\email{wenjiaxu@mail.ustc.edu.cn}
\affiliation{Laboratory of Spin Magnetic Resonance, School of Physical Sciences, Anhui Provincial Key Laboratory of Scientific Instrument Development and Application, University of Science and Technology of China, Hefei 230026, China}
\affiliation{Hefei National Research Center for Physical Sciences at the Microscale, University of Science and Technology of China, Hefei 230026, China}

\date{Zenodo v1.0.0, 2 January 2027}

\begin{abstract}
Uniform close-packed dimers on the three-dimensional simple-cubic lattice are predicted to form a classical Coulomb liquid governed by an emergent Gaussian Maxwell field, algebraic dipolar bond correlations, and an attractive $1/r$ monomer potential. We establish how much of this picture follows rigorously for the uniform matching measure on even tori $\mathbb{T}_L^3$, without assuming Gaussianity, continuum symmetry, or large-multiplicity limits. In the full all-sector ensemble, the edge-centered bond structure factor satisfies uniform two-sided matrix bounds $c P(u) \preceq S_L(k) \preceq C P(u)$ across both transverse polarizations down to the lowest lattice modes, including the constant harmonic mode ($0 < c \le \chi_L \le C$), with $S_{L,ii}(k) \ge \chi_L$ whenever $k_i = 0$. Both the full ensemble and the zero-flux sector ($\Phi=0$) obey uniform sub-Gaussian bounds for smooth divergence-free probes, with $\mathbb{P}_L(\Phi=0) \ge c L^{-3/2}$. At fixed macroscopic slope $s$, the infinite-volume entropy exhibits a two-sided quadratic gap $c|s|^2 \le \ent(0)-\ent(s) \le C|s|^2$ near $s=0$. In every subsequential bulk limit, pointwise bond correlations obey signed axial lower bounds of order $r^{-3}$ on selected parities and fail to be absolutely summable. For opposite-parity monomers, the correlation $\Xi_L(x)$ approaches a positive finite-box plateau uniformly at rate $O(r^{-1}\log(2+r))$ (improving to $O(r^{-1})$ outside axial cones), exhibits a two-sided $|k|^{-2}$ bulk Fourier pole after plateau subtraction, and yields an attractive potential $U_\infty - U_*(x)$ between $c/t$ and $C\log(2+t)/t$ along odd axes and of order $1/R$ in a positive Gaussian average over broad off-axis shells. The sharp Gaussian Maxwell limit, equality of harmonic and transverse stiffnesses, and isotropic pointwise dipolar and Coulomb coefficients remain open.
\end{abstract}
\maketitle

\section{Introduction}

Close-packed nearest-neighbor dimers on the three-dimensional simple-cubic lattice provide one of the simplest classical realizations of an emergent $U(1)$ gauge theory~\cite{Huse2003}. Because every vertex is covered by exactly one dimer, subtracting the uniform coordination-$6$ background and staggering by bipartite sublattice parity produces an exactly divergence-free lattice field $B$. Huse, Krauth, Moessner, and Sondhi~\cite{Huse2003}, Eqs.~(1)--(5), proposed that its long-wavelength fluctuations are governed by a Gaussian Maxwell weight with a single stiffness $K$, implying three concrete predictions: (i) joint convergence of smooth probes of $B$ to a Gaussian transverse field (retaining the harmonic flux mode in the full ensemble and deleting it at zero flux), (ii) pointwise dipolar bulk bond correlations decaying as $r^{-3}$ with amplitude $1/(4\pi K)$ and cancellation for parallel bonds along the $[111]$ diagonal, and (iii) an attractive $1/r$ effective potential between opposite-sublattice monomers on top of a finite core constant. The projected-white-noise formulation of the first prediction also appears in Problems 9.0.5--9.0.6 of Chandgotia, Sheffield, and Wolfram~\cite{CSW2026}.

While Monte Carlo simulations support this Coulomb-liquid scenario~\cite{Huse2003,Alet2006}, proving the sharp Maxwell limit directly for hard single-cover matchings remains difficult. Unlike smooth, uniformly convex gradient interface models~\cite{ArmstrongWu2019} or large-multiplicity multinomial dimers~\cite{KenyonWolfram2025}, the unit-weight hard-dimer space lacks continuous integration by parts and uniform ellipticity. Recent rigorous progress established a positive lower bound on the asymptotic monomer average via a corrected layer representation~\cite{Taggi2026}, geometric inequalities for monomers~\cite{HLRU}, macroscopic loops in the double-dimer model~\cite{QuitmannTaggi2022,KlippelTaggiWu2026}, and a large-deviation principle with a macroscopic entropy function at fixed flux density~\cite{CSW2026}. Yet none of these results by itself determines the low-momentum bond covariance matrix, the quadratic regularity of the entropy at zero slope, or the algebraic decay of bulk bond and monomer correlations.

In this paper we determine how much of the Maxwell law follows rigorously for uniform dimers on even simple-cubic tori $\mathbb{T}_L^3 = (\mathbb{Z}/L\mathbb{Z})^3$ ($L\ge4$ even, lattice spacing $1$). Starting from the transfer-matrix layer algebra and Taggi's corrected infrared bound~\cite{Taggi2026} (together with the site upper bound of Lees and Taggi~\cite{LeesTaggi2019} and the fixed-slope patching theory of Chandgotia, Sheffield, and Wolfram~\cite{CSW2026}), we prove nondegenerate two-sided bounds on the full transverse response across both polarizations down to the lowest modes, a quadratic small-slope entropy gap, signed $r^{-3}$ axial bond bounds with non-summability, and monomer attraction of at least inverse-distance strength along odd axes and of Coulomb order on broad off-axis shells. At the same time, we separate these proved estimates cleanly from the open sharp predictions---identifying exact logical obstructions, a fourth-cumulant double-dimer test, and sufficient Fourier regularity criteria. Complete technical proofs of all estimates are provided in the Supplemental Material.

\subsection*{Model, observables, and ensembles}

Let $\mathbb{P}_L$ denote the uniform probability measure on all nearest-neighbor perfect matchings of $\mathbb{T}_L^3$, with expectation $\mathbb{E}_L$ (or $\langle \cdot \rangle_L$). Write $p = 1/6$ and $\sigma_x = (-1)^{x_1+x_2+x_3}$. For each vertex $x \in \mathbb{T}_L^3$ and coordinate direction $i \in \{1,2,3\}$, let $n_i(x) \in \{0,1\}$ be the dimer occupation of the edge $\{x, x+e_i\}$, and define the staggered flux field
\begin{equation}
B_i(x) = \sigma_x \bigl(n_i(x) - p\bigr).
\label{eq:Bdef}
\end{equation}
Close packing enforces the exact discrete divergence-free constraint
\begin{equation}
\sum_{i=1}^3 \bigl[B_i(x) - B_i(x - e_i)\bigr] = 0, \qquad \sum_{x \in \mathbb{T}_L^3} B_i(x) = L \Phi_i.
\label{eq:divfree}
\end{equation}
Here $\Phi = (\Phi_1, \Phi_2, \Phi_3) \in \mathbb{Z}^3$ is the integer flux vector through any cross section perpendicular to $e_i$; it is independent of the chosen section, and $p$ cancels on every even section. Alongside the full (all-sector) ensemble $\mathbb{P}_L$, we consider the conditioned ensemble $\mathcal{E}_J$ fixing $\Phi_j = 0$ for all $j \in J \subseteq \{1,2,3\}$, with expectation $\mathbb{E}_J$; in particular $\mathcal{E}_{\{1,2,3\}}$ is the zero-flux sector $\Phi = 0$.

For wavevectors $k \in \frac{2\pi}{L}\mathbb{Z}^3 \cap (-\pi,\pi]^3$, we use edge-center Fourier phases,
\begin{equation}
\mathcal{B}_i(k) = L^{-3/2} \sum_{x \in \mathbb{T}_L^3} e^{-i k \cdot (x + e_i/2)} B_i(x),
\label{eq:Bhat}
\end{equation}
and define the $3 \times 3$ structure factor $S_{L,ij}(k) = \mathbb{E}_L[\mathcal{B}_i(k)\overline{\mathcal{B}_j(k)}]$ (and $S_L^J(k)$ in $\mathcal{E}_J$). Setting $u_i(k) = 2\sin(k_i/2)$, Eq.~\eqref{eq:divfree} reads $u(k)^T \mathcal{B}(k) = 0$, so $S_L(k) u(k) = 0$. Let
\begin{equation}
P(u) = I - \frac{u u^T}{|u|^2} \quad (u \neq 0), \qquad P(0) = I,
\label{eq:proj}
\end{equation}
be the orthogonal transverse projector. At $k = 0$, $\mathcal{B}_i(0) = \Phi_i / \sqrt{L}$, and cubic symmetry gives $S_L(0) = \Cov_L(\Phi/\sqrt{L}) = \chi_L I$. For a smooth vector test function $f \in C^\infty(\mathbb{T}^3; \mathbb{R}^3)$ on the continuum unit torus $\mathbb{T}^3 = (\mathbb{R}/\mathbb{Z})^3$, we define the smooth probe
\begin{equation}
X_L(f) = L^{-3/2} \sum_{x \in \mathbb{T}_L^3} \sum_{i=1}^3 f_i(x/L) B_i(x),
\label{eq:probe}
\end{equation}
using edge origins as in Eq.~(1) of Ref.~\cite{Huse2003} (edge-center and edge-origin phases agree in the scaling limit for fixed smooth $f$). Let $P_{\mathrm{div}=0}$ be the $L^2(\mathbb{T}^3; \mathbb{R}^3)$ orthogonal projection onto divergence-free fields, and $P_{\mathrm{div}=0}^0$ the same projection with the constant mode removed.

Finally, for an odd displacement $x \in \mathbb{T}_L^3$ ($\sigma_x = -1$), let $\Xi_L(x) = Z_L(0,x)/Z_L$ be the ratio of the number of matchings of $\mathbb{T}_L^3 \setminus \{0,x\}$ to the total number of matchings $Z_L$, extended by $\Xi_L(x) = 0$ on even sites. Set $A_L = 2 L^{-3} \sum_{x \in \mathbb{T}_L^3} \Xi_L(x)$ with $\widehat{\Xi}_L(k)=\sum_x e^{-ik\cdot x}\Xi_L(x)$, and define the monomer potential $U_L(x) = -\log \Xi_L(x)$ on odd sites. Throughout, $c, C > 0$ denote positive constants independent of even $L \ge 4$, direction, and choice of subsequential limit (unless subscripts indicate dependence), whose values may change from line to line.

\begin{figure}[t]
\centering
\includegraphics[width=\columnwidth]{fig1_schematic.pdf}
\caption{Cubic dimer observables (schematic). (a) The two polarizations in $u(k)^\perp$ for $0<|k|\le k_0$, shown for $k$ along $e_3$. The harmonic mode has three components. (b) Solid and dashed pairs show separate longitudinal and transverse bond probes at even and odd $t$, respectively. Open circles mark monomers. The shaded section of the broad shell $\mathcal A_R$ excludes axial cones; the signed potential difference has a positive Gaussian-weighted average of order $1/R$ there.}
\label{fig:schematic}
\end{figure}

Table~\ref{tab:summary} summarizes the proved results alongside the sharp predictions that remain open.

\begin{table*}[t]
\caption{Comparison between the proved bounds for uniform close-packed dimers on even simple-cubic tori $\mathbb{T}_L^3$ and the sharp Maxwell-liquid predictions of Ref.~\cite{Huse2003}.}
\label{tab:summary}
\small
\renewcommand{\arraystretch}{1.17}
\begin{tabular}{@{}lp{261.43pt}p{.32\textwidth}@{}}
\toprule
Observable & Proved for the uniform model & Open predictions \\
\midrule
Smooth field & Full ensemble: $cP(u)\preceq S_L(k)\preceq CP(u)$ for $|k|\le k_0$, including $k=0$. Sub-Gaussian probes in both ensembles; $\mathbb P_L(\Phi=0)\ge c L^{-3/2}$. & Joint Gaussianity, one stiffness $K$ and the matching conditional limit at zero flux. \\
\addlinespace
Entropy loss & $c|s|^2\le\ent(0)-\ent(s)\le C|s|^2$ for small fixed slope $s$ in the thermodynamic limit. & Coefficient $K/8$ of $|s|^2$ and transfer to central $O(\sqrt L)$ flux fluctuations. \\
\addlinespace
Bond tensor & In every bulk limit, longitudinal correlations at even axial distances are $\ge c/t^3$, transverse ones at odd distances $\le -c/t^3$. The tensor is not absolutely summable. & Unique limit, dipole coefficient and all directions and parities, including $[111]$ cancellation for parallel bonds. \\
\addlinespace
Monomer potential & $1/100<A\le 1/6$ in every joint bulk limit. Attraction between $c/t$ and $C\log(2+t)/t$ on odd axes; order $1/R$ in broad off-axis shell averages. & Unique limit, isotropic pointwise tail $-c/r+o(r^{-1})$, and source matching $c=K/(4\pi)$. \\
\bottomrule
\end{tabular}
\end{table*}

\section{Main Results}

The first theorem controls the full response in Fig.~\ref{fig:schematic}(a) and gives upper bounds under flux conditioning.

\begin{theorem}[Transverse response and smooth probes]
\label{thm:transverse}
Let $L \ge 4$ be even.
\begin{enumerate}
\item[(a)] \emph{Paired-layer exponential bound and zero-flux weight.} For any subset $J \subseteq \{1,2,3\}$, component $i \in \{1,2,3\}$, perpendicular axis $a \neq i$, and real weights $h(x,t)$ constant on successive layer pairs $(2s,2s+1)$ along axis $a$,
\begin{equation}
\log \mathbb{E}_J \exp\!\left(\sum_{x,t} h(x,t) B_i(x,t)\right) \le C \sum_{x,t} h(x,t)^2.
\label{eq:expbound}
\end{equation}
In particular, $S^J_{L,ii}(k) \le C$ whenever some $a \neq i$ satisfies $|k_a| \le \pi/2$, $\mathbb{E}_J e^{s\Phi_i/\sqrt{L}} \le e^{Cs^2}$ for all $s \in \mathbb{R}$, and
\begin{equation}
\mathbb{P}_L(\Phi = 0) \ge c L^{-3/2}.
\label{eq:pzero}
\end{equation}
\item[(b)] \emph{Two-sided matrix bound in the full ensemble.} There exist constants $k_0, c, C > 0$ such that for all $k \in \frac{2\pi}{L}\mathbb{Z}^3$ with $|k| \le k_0$ (including $k=0$),
\begin{equation}
c P(u) \preceq S_L(k) \preceq C P(u)
\label{eq:matrixbound}
\end{equation}
in positive-semidefinite matrix order. At $k = 0$, $\Cov_L(\Phi/\sqrt{L}) = \chi_L I$ satisfies
\begin{equation}
0 < c \le \chi_L \le C, \qquad S_{L,ii}(k) \ge \chi_L \quad (k_i = 0).
\label{eq:harmonic}
\end{equation}
\item[(c)] \emph{Smooth probes.} For every fixed $f \in C^\infty(\mathbb{T}^3;\mathbb{R}^3)$, $X_L(f)$ obeys uniform sub-Gaussian tail bounds in both $\mathbb{P}_L$ and $\mathcal{E}_{\{1,2,3\}}$. In the full ensemble,
\begin{equation}
\begin{aligned}
c \|P_{\mathrm{div}=0} f\|_2^2 &\le \liminf_{L\to\infty} \Var_L X_L(f) \\
&\le \limsup_{L\to\infty} \Var_L X_L(f) \le C \|P_{\mathrm{div}=0} f\|_2^2.
\end{aligned}
\label{eq:probevar}
\end{equation}
At $\Phi=0$ the upper bound holds with $P_{\mathrm{div}=0}^0$ in place of $P_{\mathrm{div}=0}$. In both ensembles, smooth gradients vanish in mean square.
\end{enumerate}
\end{theorem}

Equation~\eqref{eq:matrixbound} controls \emph{both} polarizations, ruling out a rank-one response. Character projection inside a paired trace gives the zero-flux upper bound without losing a factor of $\mathbb{P}_L(\Phi=0)^{-1}$. The charge-changing insertion for the lower bound leaves a fixed sector. Equation~\eqref{eq:harmonic} still permits a harmonic response strictly smaller than the transverse limit at nonzero momentum.

Our second result concerns the macroscopic entropy function $\ent(s)$ of Chandgotia, Sheffield, and Wolfram~\cite{CSW2026}, where $s \in [-1,1]^3$ ($|s|_1 \le 1$) denotes the expected direction of the dimer incident to an even vertex---twice the volume average of $B$.

\begin{theorem}[Quadratic entropy gap at small fixed slope]
\label{thm:entropy}
There exist constants $s_0, c, C > 0$ such that for all slopes $s \in \mathbb{R}^3$ with $|s| \le s_0$,
\begin{equation}
c |s|^2 \le \ent(0) - \ent(s) \le C |s|^2.
\label{eq:entgap}
\end{equation}
\end{theorem}

Theorem~\ref{thm:entropy} rules out both a cusp and a vanishing quadratic cost at the symmetric slope $s = 0$. Its proof uses the fixed-field-first order of limits (fixed tilt $h$, then $L \to \infty$, then $h \to 0$). If the entropy matched the proposed Maxwell stiffness $K$, the entropy loss would be $(K/8)|s|^2 + o(|s|^2)$. However, the variational pressure lower bound behind Eq.~\eqref{eq:entgap} incurs a finite-size dimension loss of order $1/L$ per vertex, which exceeds the $O(L^{-3})$ entropy loss at slopes $|s| = O(L^{-3/2})$ corresponding to $\Phi = O(\sqrt{L})$. Moreover, a cubic-invariant convex function comparable to $|s|^2$---such as $|s|^2 + (\sum_i s_i^4)^{1/2}$---need not even possess a Hessian at the origin.

For bulk correlations we take $L\to\infty$ first at fixed displacement.

\begin{theorem}[Bulk pointwise bond correlations]
\label{thm:bonds}
Let $\langle \cdot \rangle_*$ be any subsequential bulk limit of $\mathbb{P}_L$ along even $L$. Then there exists $c > 0$ such that for all sufficiently large positive integers $t$,
\begin{align}
\langle B_3(t e_3) B_3(0) \rangle_* &\ge \frac{c}{t^3} \qquad (t \text{ even}), \nonumber\\
\langle B_1(t e_3) B_1(0) \rangle_* &\le -\frac{c}{t^3} \qquad (t \text{ odd}),
\label{eq:bondbounds}
\end{align}
and analogously under all cubic rotations and reflections. (In finite volume they hold for $t\ge t_0$ and $L/t\ge M_0$ with fixed sufficiently large constants.) Independently, the bulk bond correlation tensor is not absolutely summable: for each $i,j$, $\sum_{x\in\mathbb Z^3}|\langle B_i(x) B_j(0)\rangle_*|=\infty$.
\end{theorem}

Theorem~\ref{thm:bonds} excludes exponential clustering and uniform entrywise $o(r^{-3})$ decay in every bulk limit, with the longitudinal-positive and transverse-negative signs matching the dipolar tensor~\cite{Huse2003} on the indicated axial parities (Fig.~\ref{fig:schematic}(b)). It leaves open uniqueness of the bulk limit, matching $O(r^{-3})$ upper bounds, off-axis directions (including the predicted parallel-bond cancellation along $[111]$), and possible oscillatory slowly decaying components at nonzero lattice wavevectors that smooth probes do not resolve.

\begin{theorem}[Monomer plateau and Coulomb-order attraction]
\label{thm:monomers}
Let $x \in \mathbb{T}_L^3$ be a shortest odd representative with $r = |x| \ge 1$.
\begin{enumerate}
\item[(a)] \emph{Uniform finite-volume plateau and axial excess.} With $1/100 < \liminf A_L \le \limsup A_L \le 1/6$~\cite{Taggi2026,LeesTaggi2019},
\begin{equation}
|\Xi_L(x) - A_L| \le C \frac{\log(2+r)}{r}.
\label{eq:monomer_unif}
\end{equation}
If at least two coordinates of $x$ have magnitude at least $R \ge 1$, the right-hand side improves to $C/R$; in particular $|\Xi_L(x) - A_L| \le C_\delta/r$ outside axial cones of opening $\delta > 0$. Along odd axes ($t\ge t_0$, $L/t\ge M_0$),
\begin{equation}
\Xi_L(t e_i) - A_L \ge \frac{c}{t} - \frac{C}{L}.
\label{eq:monomer_axis}
\end{equation}
\item[(b)] \emph{Two-sided Fourier pole.} There exist constants $m_0, k_0, c, C > 0$ such that
\begin{equation}
c |k|^{-2} \le \widehat{\Xi}_L(k) \le C |k|^{-2}, \qquad \frac{m_0}{L} \le |k| \le k_0,
\label{eq:monomer_pole}
\end{equation}
with the opposite-sign parity partner at $\boldsymbol{\pi}=(\pi,\pi,\pi)$. After subtracting the plateau, the same pole bounds hold almost everywhere near zero for the Fourier density in any joint bulk limit as in (c).
\item[(c)] \emph{Bulk potential and broad-shell attraction.} Along any joint subsequence with $A_L \to A \in (1/100, 1/6]$ and pointwise $\Xi_L(x) \to \Xi_*(x)$, the potential $U_* = -\log \Xi_*$ approaches $U_\infty = -\log A < \infty$ uniformly at large odd $r$. Along odd axes, for large odd $t$,
\begin{equation}
\frac{c}{t} \le U_\infty - U_*(t e_i) \le C \frac{\log(2+t)}{t}.
\label{eq:U_axis}
\end{equation}
Moreover, there exist fixed $0 < a < B$ and $\delta > 0$ such that, letting $\mathcal{A}_R$ denote the set of odd sites with $aR \le |x| \le BR$ whose second-largest coordinate magnitude is at least $\delta |x|$ and setting $w(y) = e^{-|y|^2/2}$,
\begin{equation}
\frac{c}{R} \le R^{-3} \sum_{x \in \mathcal{A}_R} w(x/R)\bigl[U_\infty - U_*(x)\bigr] \le \frac{C}{R}
\label{eq:broadshell}
\end{equation}
for all sufficiently large $R$. In particular, at least $c' R^3$ odd sites in $\mathcal{A}_R$ satisfy $U_\infty - U_*(x) \ge c''/R$.
\end{enumerate}
\end{theorem}

Equation~\eqref{eq:U_axis} excludes exponentially fast saturation to the plateau and fixes the axial logarithmic decay exponent to $1$ with the attractive sign. Equation~\eqref{eq:broadshell} confirms genuine $1/R$ attraction on a positive fraction of sites well away from the coordinate axes, without assuming a radial power law; the constants are uniform, while the realizing sites may vary with $R$ and the bulk subsequence.

\section{Decisive Proof Mechanisms}

Sections~2--8 of the Supplemental Material give the full proofs.

\subsection{Layer transfer algebra and external inputs}

Choosing one coordinate as layer time, let $V = (\mathbb{Z}/L\mathbb{Z})^2$ be the $N = L^2$-site cross section. On $\bigotimes_{x \in V} \mathbb{C}^2$, let $b_x = |0\rangle\langle 1|_x$, $n_x = b_x^* b_x$ (occupation of a crossing dimer), $X = \prod_{x \in V}(b_x + b_x^*)$, and $b_e = b_x b_y$ for a horizontal edge $e = xy$. For horizontal activities $w_e$, the one-step transfer matrix
\begin{equation}
W(w) = \prod_e (1 + w_e b_e) X
\label{eq:transfer}
\end{equation}
satisfies $W(w)^T = W(w)$ and the exact transport identity $b_x W(w) = W(w) b_x^T$: complementing the incoming occupation set and removing disjoint horizontal pairs cannot reuse a vertex by nilpotence. For $w_e \equiv 1$, $W = W(1)$ is real symmetric and invertible, $Z_L = \Tr W^L$, and $\rho = W^L/Z_L$ is a positive trace-one seam state. The conserved integer charge $Q = \sum_{x \in V} \sigma_x n_x$ (with two-dimensional parity on $V$) obeys $W(w) Q = -Q W(w)$ and coincides with $\Phi_{\mathrm{time}}$ up to the seam sign.

Our external inputs are Taggi's corrected layer argument~\cite{Taggi2026} (v4, p.~3 and Sec.~5.2, Lemma~5.4 and Propositions~5.5--5.6), which uses the crossing-edge contact $2/3$ and gives $\liminf A_L>1/100$, and the Lees--Taggi site upper bound $\Xi_L \le 1/6$~\cite{LeesTaggi2019} (Remark~2.5). With $\epsilon(k) = 4\sum_j \sin^2(k_j/2)$, Taggi's bound and sublattice parity give
\begin{equation}
-\frac{2}{3\epsilon(k + \boldsymbol{\pi})} \le \widehat{\Xi}_L(k) \le \frac{2}{3\epsilon(k)}
\label{eq:taggi}
\end{equation}
away from the respective poles. For $D_q = N^{-1/2}\sum_{x \in V} e^{-iq\cdot x} b_x$, the time-$t$ horizontal Fourier transform $F_q(t) = \sum_{x \in V} e^{-iq\cdot x} \Xi_L(x,t)$ satisfies $F_q(1) = \langle D_q^* D_q \rangle_\rho$ and $\langle D_q D_q^* \rangle_\rho = F_q(1) + 2/3$. Inverting Eq.~\eqref{eq:taggi} in time gives $F_0(1) = N A_L/2 + O(L)$ and $0 \le F_q(1) \le C/d(q)$ for $d(q) = \min(\dist(q,0),\dist(q,\boldsymbol{\pi})) > 0$.

\subsection{Paired-layer Schatten--H\"older bound and sector projection}

To prove Eq.~\eqref{eq:expbound} for coefficients $h(x,t)$ paired across layers $(2s, 2s+1)$ along a perpendicular axis $a \neq i$, we project onto $\Phi_j = 0$ ($j \in J$) by integrating horizontal characters $w_e = \exp(i \sigma_x \theta_j/L)$ on the first layer of each pair and $\overline{w}_e$ on the second, and restricting to $Q = 0$ if $a \in J$. For disjoint active edges (split by starting parity and apply Cauchy--Schwarz otherwise), write $U = W(w)$ on the invariant subspace. The unperturbed integrand is $\Tr(UU^*)^{L/2} \ge 0$. Transporting the first-layer edge perturbation across $U$ via $b_x W = W b_x^T$ pairs it with the second layer into a tensor product $M_s$ of local factors $[1 + w_e(e^v - 1)b_e^*][1 + \overline{w}_e(e^{-v} - 1)b_e]$ with $v=\sigma_x h(x,2s)$. The linear term is skew-adjoint, yielding $\|M_s\| \le \exp(C \sum v^2)$. Schatten--H\"older with exponent $L$ bounds $|\Tr \prod_s U M_s U^*| \le \Tr(UU^*)^{L/2} \prod_s \|M_s\|$. Integrating over $\theta$ and dividing by the positive unperturbed integral directly yields Eq.~\eqref{eq:expbound} without dividing by $\mathbb{P}_L(\Phi=0)$. Averaging over the two layer pairings gives bounded inverse multipliers on $|k_a| \le \pi/2$, and integrating the nonnegative conditional characteristic function over $|\theta| \le c/\sqrt{L}$ iterates to $\mathbb{P}_L(\Phi=0) \ge c L^{-3/2}$.

\subsection{Charge-shift winding, neutralized uncertainty, and both polarizations}

At $k = 0$, the uniform deletion operator $Y = N^{-1}\sum_{x \in V} b_x$ has $\langle Y^* Y \rangle_\rho = A_L/2 + O(1/L) \ge c > 0$. Writing $R = \rho^{1/2}$, the $W$-eigenbasis pair representation with contact cost $2/(3N)$ bounds the Hilbert--Schmidt commutator $\|[R, Y]\|_2^2 \le C/L$. Splitting $Y = Y_+ + Y_-$ by sublattice isolates a unit-charge-shifting operator $D$ ($[Q,D] = \pm D$, $\|D\| \le 1$) with $\langle D^* D \rangle_\rho \ge c$ and $\|[R, D]\|_2^2 \le C/L$. Expanding $\langle D^* D \rangle_\rho = |\sum_{ij} |D_{ij}|^2 (q_i - q_j) (r'_j)^2|$ in a joint eigenbasis with eigenvalues $q_j,r'_j$ of $Q,R$, respectively, gives $\langle Q^2 \rangle_\rho \ge c L$, which with Eq.~\eqref{eq:expbound} establishes $c \le \chi_L \le C$.

At small nonzero horizontal momentum $q$ ($b = |q| > 0$), define the modulated seam charge $H_q = N^{-1/2}\sum_x \sigma_x e^{iq\cdot x}(n_x - p)$ and $D = N^{-1/2}\sum_x \sigma_x e^{-iq\cdot x} b_x$. The composite insertion $T = Y^* D$ contains charge $0$ and $\pm 2$ pieces; since both $H_q$ and $\rho$ commute with $Q$, replacing $T$ by its neutral projection $T_0 = (2\pi)^{-1}\int_0^{2\pi} e^{i\alpha Q} T e^{-i\alpha Q}\,d\alpha$ preserves $\langle [H_q, T_0]\rangle_\rho = \langle [H_q, T]\rangle_\rho = \langle D^* D/N - Y^* Y \rangle_\rho$ (of magnitude $\ge c > 0$) while contracting $\langle T_0^* T_0 + T_0 T_0^* \rangle_\rho \le \langle T^* T + T T^* \rangle_\rho \le C(1 + F_q(1))$. For eigenvalues of $\rho$, factoring $p_i - p_j = (\sqrt{p_i} - \sqrt{p_j})(\sqrt{p_i} + \sqrt{p_j})$ yields the finite-state uncertainty bound
\begin{equation}
c \le 2 \|[R, H_q]\|_2^2 \langle T_0^* T_0 + T_0 T_0^* \rangle_\rho \le C V_q (1+F_q(1)),
\label{eq:uncert}
\end{equation}
where $V_q = \langle H_q^* H_q \rangle_\rho \le C b$ by Theorem~\ref{thm:transverse}(a) and divergence. Using $F_q(1)\le C/b$ and $V_q\le Cb$ gives
\begin{equation}
\frac{c}{b} \le F_q(1) \le \frac{C}{b}, \qquad c b \le \|[R, H_q]\|_2^2 \le C b.
\label{eq:bothbounds}
\end{equation}

Using $\|[R, H_q]\|_2^2$ rather than $V_q$ is decisive even at the lowest momentum $b = 2\pi/L$: a static ($\theta=0$) atom of weight $O(b)$ would satisfy $V_q \asymp b$ yet contribute zero to $[R, H_q]$. Setting $m = L/2$ directly (valid for both even and odd $m$), complex symmetry of $H_q$ in the real $W$-eigenbasis and normality of $H_q$ give
\begin{align}
\frac{1}{2}\|[R, H_q]\|_2^2 &= C_q(0) - \Tr(R H_q^* R H_q) \nonumber\\
&\le C_q(0) - C_q(m) \nonumber\\
&= \frac{2}{L} \sum_{n \text{ odd}} S_{L,33}(q, 2\pi n/L),
\label{eq:staticremove}
\end{align}
where $C_q(t) = (-1)^t Z_L^{-1} \Tr(H_q^* W^t H_q W^{L-t})$. Combined with the upper envelope $S_{L,33}(q,\theta) \le C\min(1, b^2/\ell^2)$ ($\ell = 2|\sin(\theta/2)|$), Eq.~\eqref{eq:staticremove} isolates a nonzero frequency $\theta_* \asymp b$ with $S_{L,33}(q,\theta_*) \ge c$. Comparing eigenpair kernels then gives the diagonal bound $S_{L,33}(q,\theta) \ge c b^2/(b^2 + \ell^2)$ for $|\theta| \le \pi/2$.

To lift diagonal bounds to both transverse polarizations, we observe that the $2 \times 2$ horizontal block $S_{L,\parallel}(q,\theta)$ is nondecreasing in $|\theta|$ in positive-semidefinite order: apart from a frequency-independent same-edge contact term, every non-atomic eigenpair kernel has nonnegative derivative with respect to $\ell^2$ and the endpoint atoms have the corresponding signs. At $\theta = 0$, divergence and permuted diagonal bounds control the unique horizontal transverse polarization; monotonicity extends this lower bound to $|\theta| > 0$. Subtracting $(v_a/u_a)u$ from a test vector $v$ when $u_a\ne0$ (using reflection when $u_a=0$) and summing over the three choices of time axis $a$ yields Eq.~\eqref{eq:matrixbound}, while increasing the two perpendicular momentum magnitudes from zero at $k_i = 0$ yields $S_{L,ii}(k) \ge \chi_L$.

\subsection{Coherent exponential insertion and fixed-slope patching}

To prove the upper bound on the entropy loss in Theorem~\ref{thm:entropy}, we consider the tilted pressure $p_L(h) = (LN)^{-1}\log \Tr(|W|^L e^{LhQ})$ (fixed $h$, then $L \to \infty$). Let $J = \sum_{\sigma_x=+1} b_x^*$, so $[Q, J] = J$ and $WJ = J^* W$. By the positive average, the estimate for $F_0(1)$, and sublattice symmetry, $\Tr(\rho J^* J) \ge c_0 N^2$, so a simultaneous unit eigenvector $\psi$ of $Q$ and $|W|$ satisfies $|W|\psi = \lambda \psi$, $\|J\psi\|^2 \ge c_1 N^2$, and $\lambda^L \ge c_2 Z_L / 2^N$.

Rather than decomposing into total-spin multiplets, we set $A = (J + J^*)/2$. By $e^{i\pi Q}$ symmetry, the spectral measure of $A$ in $\psi$ is symmetric, supported in $[-N, N]$, and has second moment at least $c_1 N^2/4$, placing fixed positive mass above $cN$. For $F \in \{A, J^*\}$, the single-site factors of $e^{sF} e^{-sJ}$ have skew-adjoint linear term, giving $\|e^{sF} e^{-sJ}\| \le e^{C N s^2}$ for $|s| \le 1$ (and symmetrically with $F, J$ exchanged). Hence $g(t) = \log \|e^{tJ}\psi\|$ satisfies $c t N - C N t^2 - O(1) \le g(t) \le tN$. Charge orthogonality makes $g(t)$ convex in $\log t$, so the secant inequality yields $g(t e^{2h}) - g(t) \ge c' h t N$ for small $t, h > 0$ and large $tN$.

Now let $B = W e^{hQ}$ and $M = \|B\|$. Using $B e^{uJ} = e^{u e^h J^*} B$ and the product bound gives $\|e^{u e^h J} B v\| \le e^{C N u^2 e^{2h}} M \|e^{uJ} v\|$. Applying this twice ($u = t, t e^h$) to $\psi$ and using $B^2 = W^2$ (since $W$ reverses $Q$), so $B^2 \psi = \lambda^2 \psi$, cancels the unknown charge of $\psi$ and yields
\begin{equation}
\begin{aligned}
2\log(M/\lambda)&\ge g(te^{2h})-g(t)-CNt^2\\
&\ge c''htN-CNt^2.
\end{aligned}
\label{eq:Mbound}
\end{equation}
Choosing $t = \beta h$ with small fixed $\beta > 0$ and using $M^L \le \Tr(|W|^L e^{LhQ})$ gives $p_L(h) - p_L(0) \ge c h^2 - (\log 2)/L + (\log c_2)/(LN)$. Identifying $\limsup_{L\text{ even}} p_L(h) = \max_{|v|\le 1}\{\ent(ve_3) + hv/2\}$ via Theorem~5.3.5 of Ref.~\cite{CSW2026} (at fixed rational $v$ before sending the collar fraction to zero, verifying the face-patch flux condition directly by volume averaging), Legendre duality and cubic symmetry yield Eq.~\eqref{eq:entgap}.

\subsection{Spectral signs for bulk bonds and monomers}

For Theorem~\ref{thm:bonds}, Eq.~\eqref{eq:bothbounds} and $C_q(0) - C_q(t) \le C b^2 t$ force $C_q(t) \ge c' b$ on an annulus $b \asymp 1/t$. For even $t$, every other $q$ contributes nonnegatively, yielding $\langle B_3(te_3)B_3(0)\rangle \ge c/t^3$. For odd $t$, the inverse time transform $G_q(t)$ of the horizontal block satisfies $-G_q(t) \succeq 0$ at every $q$, and divergence expresses $u_\parallel^*(-G_q(t)) u_\parallel = C_q(t-1) + C_q(t+1) - 2 C_q(t)$, which is bounded below by $c b^3$ on the same annulus after separating nearly static modes via $S_{L,33}(q,0) \le C$; horizontal symmetry gives $\langle B_1(te_3)B_1(0)\rangle \le -c/t^3$. Non-summability follows independently because Eq.~\eqref{eq:matrixbound} forces the bulk spectral density near $k=0$ to lie between $cP(u)$ and $CP(u)$, whereas divergence forces incompatible directional limits for any continuous entry (Supplemental Material, Sec.~7).

For Theorem~\ref{thm:monomers}, taking the longest displacement coordinate as time gives $|F_q(t)| \le C\min(d^{-1}, t^{-1}d^{-2})$, whose dyadic sum yields Eq.~\eqref{eq:monomer_unif}, while for odd $t$, $F_q(t) \ge F_q(1) - Ct$ combined with Eq.~\eqref{eq:bothbounds} yields Eq.~\eqref{eq:monomer_axis}. When two coordinate magnitudes are $\ge R$, discrete summation by parts twice in the selected dyadic frequency shell removes the logarithm. Choosing the smallest absolute component of $k$ as time and using $F_q(1) \ge c/b$ establishes the two-sided pole Eq.~\eqref{eq:monomer_pole} for $m_0/L \le |k| \le k_0$. On any joint bulk subsequence, $E(x) = \Xi_*(x) - A \mathbf{1}_{\{x\text{ odd}\}}$ has an $L^1$ Fourier density $f(k)$ obeying $c/|k|^2 \le f(k) \le C/|k|^2$ almost everywhere near $0$. Testing against the Gaussian weight $w(x/R)$ selects the origin pole at order $1/R$, and dyadic shell counting using the off-axis $C/R$ bound shows that removing $|x| < aR$, $|x| > BR$, and narrow axial cones of width $\delta$ costs less than half the lower bound, yielding Eq.~\eqref{eq:broadshell}.

\section{Open Questions, Diagnostics, and Physical Context}

The bounds exclude a localized-flux phase, short-range bond clustering, a cusp or flat bottom in $\ent(s)$, and exponential saturation of the monomer potential. What would identify the Maxwell law~\cite{Huse2003}?

\emph{Sector window and conditioning.}---A quadratic large-deviation rate does not force a Gaussian central limit: integer-flux weights $\exp(-a|m|^2/(2L))[1 + \eta\cos(|m|^2/L)]$ ($0 < \eta < 1$) retain the exact quadratic rate and Hessian at fixed flux density $m/L^2$, have positive isotropic covariance, and yet converge to a non-Gaussian central density. Likewise, doubling the variance of independent transverse Gaussian modes exclusively on the event $m = 0$ changes the unconditional law in total variation by $O(L^{-3/2})$ while altering the entire conditional limit at $\Phi = 0$. Establishing the conditioned Maxwell limit therefore requires a uniform local limit with insertions or a direct fixed-sector argument.

\emph{Fourth-cumulant double-dimer test.}---For each fixed odd order, moments of trigonometric probes vanish at large $L$ by unit translation. It would suffice to show $S_L(2\pi n/L)\to K^{-1}P(n)$ for every fixed $n\in\mathbb Z^3$ and vanishing of all even connected moments of order $\ge4$. The same criterion applies separately in the zero-flux law with the constant mode deleted. Superposing two independent matchings decomposes their union into doubled edges and alternating cycles $\gamma$ with independent fair colorings. Letting $a_\gamma(f)$ denote the signed line sum of $f$ along $\gamma$ divided by $L^{3/2}$ and $V = \sum_\gamma a_\gamma^2$, independence gives the exact identities
\begin{equation}
\begin{aligned}
2\Var_L X_L(f)&=\mathbb E V,\\
2\kappa_4(X_L(f))&=3\Var V -2\mathbb E\sum_\gamma a_\gamma^4.
\end{aligned}
\label{eq:cumulant}
\end{equation}
Macroscopic loops~\cite{QuitmannTaggi2022} alone do not enforce this cancellation. The qualitative loop conclusion follows from the corrected monomer average~\cite{Taggi2026} and the bipartite conversion in Proposition~6.1 of Ref.~\cite{KlippelTaggiWu2026}. Its Theorem~3.1 requires $g_{d,w}<4/3$, which fails for simple random walk in three dimensions. Fixing both fluxes also constrains the cycle colorings.

\emph{Sufficient bulk Fourier criteria and off-axis signs.}---A unique bulk bond correlation measure with edge-origin spectrum $\chi \zeta(k)(I - kk^T/|k|^2)$ ($\zeta$ a smooth cutoff equal to $1$ near $0$) plus a remainder having integrable weak derivatives through order $3$ would yield the exact pointwise dipole tensor $\chi(3x_i x_j - |x|^2\delta_{ij})/(4\pi |x|^5) + o(r^{-3})$. Conversely, an independent divergence-free field with a bounded angular singularity at a nonzero lattice wavevector adds oscillatory $r^{-3}$ real-space terms invisible to smooth probes. For monomers, a unique plateau $A$ \emph{and} a unique bulk correlation $\Xi_*$ whose plateau-subtracted Fourier density has the form $f(k) = D[\zeta(k)/|k|^2 - \zeta(k-\boldsymbol{\pi})/|k-\boldsymbol{\pi}|^2] + g(k)$ with $g\in W^{1,1}$ on the frequency torus would give $\Xi_*(x) = A + D/(2\pi r) + o(r^{-1})$ on odd sites and $U_\infty - U_*(x) = c/r + o(r^{-1})$ with $c = D/(2\pi A)$. (A common plateau alone does not identify fixed-displacement values.) Moreover, the pole and broad-shell bounds~\eqref{eq:monomer_pole} and \eqref{eq:broadshell} alone do not force pointwise attraction along every off-axis ray: subtracting $D'/r$ on the sparse cubic orbits of $(2^j + 1)(1,1,1)$ changes the Fourier transform by a bounded amount and the normalized shell average by $O_{D'}(R^{-4})$ while making the excess negative at those selected $[111]$ sites for large $D'$. This perturbation violates a separate matching constraint: the through-vertex reflection inequality of Ref.~\cite{HLRU} (Theorem~2.3) makes $\Xi_*$ nonincreasing in each absolute coordinate in steps of two, so $\Xi_*(x)\ge A$ on all odd sites (Supplemental Material, Sec.~9.2). Linking $c = D/(2\pi A)$ to the Maxwell source prediction $c = K/(4\pi)$ requires an additional charged-sector stability input beyond a sourceless central limit theorem.

\emph{Relation to numerical and theoretical literature.}---Existing numerical evidence remains consistent with a single-stiffness Maxwell liquid: Ref.~\cite{Huse2003} measured the parallel-bond exponent $3.00 \pm 0.02$ and fitted $K = 4.9$ from a finite-box correlation shape, while Alet \emph{et al.}~\cite{Alet2006} obtained $K = 5.12(1)$ at infinite temperature from the flux variance $1/K = \langle |\Phi|^2 \rangle/(3L)$ and reported Gaussian-consistent flux fourth-moment ratios. Because the two estimators differ and the first fit has no comparable systematic uncertainty, a comparison at the precision of the flux measurement remains open. Near-transition monomer collapses at finite interaction~\cite{Misguich2008} and extra flux classes in dimer-loop ensembles with nontrivial loop fugacities~\cite{KunduDamle2026} probe different ensembles. On the analytical side, the present transfer bounds concern hard single coverings, in contrast to the uniformly elliptic gradient models of Ref.~\cite{ArmstrongWu2019} and the large-multiplicity limit of multinomial dimers~\cite{KenyonWolfram2025}. The coordinate-layer proof also differs from the $[111]$ boson mapping~\cite{PowellChalker2008}, the Hamiltonian tower-of-states construction~\cite{Tasaki2019}, and Goldstone-mode bounds under a pure-power hypothesis~\cite{Koma2020}.

\begin{acknowledgments}
\emph{Acknowledgments.}---We thank the Supercomputing Center of the University of Science and Technology of China for providing numerical computing services and AI infrastructure. The \href{https://zenodo.org/records/25894573/files/Supplement.pdf}{Supplement} and \href{https://doi.org/10.5281/zenodo.25894573}{full source archive} are available on Zenodo. This work is part of the \href{https://github.com/jiaxu-wen/Torchbearer}{Torchbearer project}~\cite{TorchbearerWen2026}.

\emph{AI disclosure.}---GPT-6.3 Astra contributed to all mathematical and physical derivations. Gemini 4 Neon contributed to writing the manuscript.
\end{acknowledgments}

\end{document}